\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\topic}[1]{\subsubsection*{#1}}
\newcommand{\flag}[1]{\par\smallskip\noindent #1\par\smallskip}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}

\newcommand{\G}{\Gamma}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}

\newcommand{\F}{\mathcal F}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\law}{\operatorname{Law}}
\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\arc}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\done}{\hfill\(\square\)}
\newcommand{\HH}{\mathsf H}
\title{Simultaneous Modular Equidistribution from Positive Digit Entropy}
\author{Tuomas Peronvuo}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study simultaneous empirical measures of modular lattice trajectories with a common parameter sampled from an ergodic positive-entropy measure invariant under multiplication by an integer $b\ge2$. For fixed $C^{1,1}$ functions with nonvanishing derivatives, we characterize product Haar limits by the absence of rational fractional-linear relations. We describe subsequential limits for moving tuples in predetermined subexponential families and give an exceptional-prefix bound for analytic tuples on positive-entropy subshifts. Applications include simultaneous continued-fraction patterns in successive powers at comparable denominator scales.
\end{abstract}

\section*{Introduction and main theorem}
Let $b\ge2$ be an integer. Pick $\xi$ from any ergodic probability $\mu$ invariant under multiplication by $b$ modulo one, with strictly positive entropy. Follow several lattice trajectories built from the same $\xi$ at exactly the same times. The source digits may be dependent. No mixing rate is assumed.

\subsection*{Theorem A \quad Fixed functions}
Use column lattices in $X=G/\G$, where $G=\mathrm{SL}_2(\R)$, $\G=\mathrm{SL}_2(\Z)$, with Haar probability $m$. Put
\[
 a=\diag(b^{-1/2},b^{1/2}),\qquad u(x)=\mat{1}{0}{x}{1},
 \qquad L_k(y)=a^k u(y)\Z^2.
\]
Let $f_1,\ldots,f_r$ be a fixed finite list of real $C^{1,1}$ functions on $[0,1]$ with nonvanishing derivatives. Here $C^{1,1}$ means that the first derivative is Lipschitz. For $\mu$-almost every $\xi$, the joint empirical measures converge. Their limit is $m^{\otimes r}$ if and only if no pair of values indexed by $i\ne j$ is related by a rational fractional-linear transformation. More precisely, the exclusion is
\[
 f_j(\xi)\ne \frac{A f_i(\xi)+B}{C f_i(\xi)+D}
 \quad\text{for all } \mat{A}{B}{C}{D}\in\mathrm{GL}_2(\Q)
\]
whenever the denominator is nonzero. This also excludes repeated values.
\flag{Under this exclusion, for every bounded continuous $F$ on $X^r$,
\[
 \frac1N\sum_{k=0}^{N-1} F\big(L_k(f_1(\xi)),\ldots,L_k(f_r(\xi))\big)
 \longrightarrow \int F\,dm^{\otimes r}.
\]
The same conclusion holds on any fixed interval of times $cN\le k<dN$ with $0\le c<d\le1$, with the corresponding normalization.}
With rational relations, the limit is a product over equivalence classes of translates of Haar measures on finite covers of $X$. Section 2 specifies those measures. One can retain the digit process in the limit, independently of these lattice statistics.

\section{A simultaneous approximation law}
For $0<\eta<1/\sqrt2$ and $Q_k=b^{k/2}$, let $E_k(y)$ mean that there is an integer $q$ such that
\[
 1\le q<\eta Q_k,\qquad \|qy\|_{\R/\Z}<\eta/Q_k.
\]
For $\mu$-almost every $\xi$, the frequency of $E_k(\xi),E_k(\xi^2),\ldots,E_k(\xi^r)$ occurring together is
\[
 \boxed{\displaystyle \left(\frac{2\eta^2}{\zeta(2)}\right)^r.}
\]
The denominators in the different events can differ. The full vector of indicators has the limiting law of independent Bernoulli variables at this common scale. This also applies to a prescribed list of translates $\xi+\alpha_i$ whose pairwise differences are irrational.

\textbf{Proof from Theorem A.} A rational fractional-linear relation between distinct positive integral powers gives a nonzero polynomial in $\xi$. The four exponents $i+j,i,j,0$ are distinct. Between translates, an identity would require a rational difference. A positive-entropy ergodic digit law has no atoms. Only a countable union of finite sets needs to be removed. For powers, apply the theorem on $[1/l,1]$, $l\ge2$, extending each function to the left by its tangent line.

For all sufficiently large $k$, the event is exactly that $L_k(y)$ meets the open square $(-\eta,\eta)^2$ away from zero. The first coordinate of the integer vector cannot be zero. Two independent vectors in the square would have absolute determinant less than $2\eta^2<1$. Thus a hit contributes exactly two opposite primitive vectors. The primitive Siegel mean formula gives expected count $4\eta^2/\zeta(2)$ under Haar probability. The boundary has zero measure by the same formula. Apply weak convergence, also to intersections and complements. \done

\topic{What happens when the two parameters approach each other?}
For a prescribed sequence $\delta_N\to0$, suppose
\[
 \rho=\lim_{N\to\infty}\min(1,-N^{-1}\log_b|\delta_N|),
 \qquad -\log_b 0=+\infty .
\]
Theorem B below gives the almost sure joint limit for $\xi$ and $\xi+\delta_N$,
\[
 \rho\,\Delta_*m+(1-\rho)m^{\otimes2},\qquad \Delta(L)=(L,L).
\]
In particular the simultaneous hit frequency converges to $\rho p+(1-\rho)p^2$, where $p=2\eta^2/\zeta(2)$. Section 9 proves this assertion. The next two pages give a second application, to continued fraction patterns in powers of one point.
\subsection*{Prescribing words in several powers}
Let $E\subset\R/\Z$ be closed and forward invariant under multiplication by $b$ with $D=\dim_H E>0$. Use representatives in $[0,1)$. Single-coordinate continued-fraction density for positive-entropy $\times b$-invariant measures (including the middle-thirds Cantor set) is due to Einsiedler--Fishman--Shapira (2011); Theorem A upgrades this to simultaneous joint equidistribution across all positive powers.

\flag{There is a subset of $E$ of Hausdorff dimension $D$ such that, for every $r$ and every list of finite words $w_1,\ldots,w_r$ of positive continued fraction digits, a set of $k$ of positive lower density has the following property. For each $1\le i\le r$, some convergent of $\xi^i$ has denominator in $(Q_k,2Q_k)$ and is immediately followed by the word $w_i$ in the continued fraction of $\xi^i$.}

The indices of those convergents may differ. In particular every $\xi^i$ has dense orbit under the Gauss map $y\mapsto\{1/y\}$. This assertion for $E$ uses positive dimension. It leaves the zero-dimensional question open.

\topic{A criterion in the lattice space}
For a word $w$, let $I_w\subset(0,1)$ be the interior of its regular continued fraction cylinder. Use the open subset of $X$ consisting of lattices admitting an oriented basis with columns
\[
        (r_0,-s)^{\mathsf T},\quad (r_1,t)^{\mathsf T},
        \qquad 0<r_0<r_1,\quad 1<r_1<2,\quad
        s>0,\quad t/s\in I_w .
\]
This set has positive Haar mass. Choose $r_0,r_1$ as indicated, $\alpha\in I_w$, $s=(r_1+r_0\alpha)^{-1}$ and $t=\alpha s$ to obtain determinant one.

For $L_k(y)$ with $y$ irrational, undo the transformation to write the integer columns as $(q,-p)^{\mathsf T},(q',-p')^{\mathsf T}$. Then $0<q<q'$, $Q_k<q'<2Q_k$, $pq'-p'q=1$ and
\[
            y=\frac{p'+\alpha p}{q'+\alpha q},
            \qquad \alpha=\frac{q'y-p'}{p-qy}=\frac ts .
\]
For $q'>1$, the two finite regular expansions of $p'/q'$ give the two possible preceding convergents with positive denominator below $q'$, one for each determinant sign. Indeed their signs are opposite, and each determinant equation fixes the preceding denominator modulo $q'$. Thus one expansion has predecessor $p/q$. Appending the digits of $\alpha$ to that expansion gives $y$ by the displayed identity. This proves the word criterion.

\subsection*{Full dimension inside the prescribed set}
Take the product of the preceding open sets for the words $w_i$. Theorem A applied to the powers, as in Section 1, gives the required positive lower frequency for every positive-entropy ergodic digit law, by the open-set inequality for weak convergence. We may impose all the requirements on a single full-measure set by countability. We also discard the countably many parameters for which some positive power is rational.

\topic{Selecting a law of full dimension}
Let $Y$ be the closed one-sided shift space of digit expansions with value in $E$ modulo one. It is forward invariant. If $M_n$ is its number of length-$n$ prefixes, the covering by their intervals of length $b^{-n}$ gives
\[
         h_{\rm top}(Y)=\lim_{n\to\infty}\frac{\log M_n}{n}\ge D\log b.
\]
There is an ergodic measure of maximal entropy on this finite-alphabet subshift. Indeed entropy is the infimum of normalized block entropies for stationary laws and hence upper semicontinuous. Use compactness, the variational principle and ergodic decomposition. The resulting measure is nonatomic, so passage from digits to the circle preserves its entropy $h_{\rm top}(Y)$ by removal of the countable ambiguity set.

Every full-measure set for the image measure has Hausdorff dimension at least $h_{\rm top}(Y)/\log b$. For any $0<\epsilon<h_{\rm top}(Y)$, Shannon--McMillan--Breiman gives a positive-mass subset on which the probability of the prefix containing the point is at most
\[
                    \exp\big(-n(h_{\rm top}(Y)-\epsilon)\big)
\]
for all $n$ beyond a common threshold. An interval of length at most $b^{-n}$ meets at most three such grid intervals, counting endpoints. Restrict the measure to this subset of the full-measure set, apply the mass distribution principle and let $\epsilon$ decrease to zero. Since the set is contained in $E$, its dimension equals $D$. \done

\topic{Example}
Inside the middle-thirds Cantor set the dimension is $\log 2/\log 3$. The conclusion gives that same dimension for parameters realizing all finite lists of prescribed words in their successive powers at comparable denominator scales. The law chosen in the argument can have highly dependent digits on a general invariant set.
\section{Moving parameters and arithmetic labels}
At horizon $N$, prescribe a nonempty finite family $\F_N$ of $r$-tuples with $\log|\F_N|=o(N)$. Throughout these families impose common bounds
\[
 |f|\le C,\qquad 0<c\le |f'|\le C,\qquad \operatorname{Lip}(f')\le C .
\]
The families are fixed before sampling. After sampling $\xi$, one tuple may be chosen per horizon. We first use frames of determinant one with equal infinitesimal speeds. For $d\ne0$ define
\[
 D_d=\diag(\sqrt{|d|},\operatorname{sgn}(d)/\sqrt{|d|}),
 \qquad J_d=\diag(1,\operatorname{sgn}(d)).
\]
Write $F_i=F_{i,N}(\xi)=D_{f_i'(\xi)}u(f_i(\xi))J_{f_i'(\xi)}$. The lattice $a^k F_i\Z^2$ is the image of $L_k(f_i(\xi))$ by $D_{f_i'(\xi)}$. Both determinant signs act on lattices and preserve Haar probability. For $\xi,\xi'$ in a common closed length-$k$ cylinder, putting $t=b^k(\xi'-\xi)$ gives
\[
 a^kF_{i,N}(\xi')F_{i,N}(\xi)^{-1}a^{-k}
       =u(t)+O(b^{-k}). \tag{1}
\]
Indeed the signs are constant, the diagonal changes by $O(b^{-k})$, and Taylor's remainder contributes $O(b^k b^{-2k})$ to the lower entry. The estimate is uniform.

\topic{A countable set of comparisons}
Let $\C=\{M\in G:M\text{ is proportional to a rational matrix}\}$. This group commensurates $\G$. Clearing denominators in $M$ and $M^{-1}$ up to scalars shows that $\G\cap M^{-1}\G M$ contains a principal congruence subgroup. Each double coset $\G M\G$ is discrete and closed, with entries in a fixed scalar multiple of $\Z$. There are finitely many of its matrices in any bounded region.

Take a subsequence along which all $f_i(\xi), f_i'(\xi)$ converge and, for every index pair $i,j$ and every $M\in\C$, the limit below exists. Write
\[
 B_N=F_j M F_i^{-1},\qquad
 \rho_{ji}(M)=\lim_N\left[-\frac1N\log_b |(B_N)_{21}|\right]_0^1 ,
 \qquad [s]_0^1=\min(1,\max(0,s)).
\]
Use $-\log_b 0=+\infty$. Such extractions always exist by countability. The exceptional set of source points may depend on the prescribed families. For $0<t<1$ join $i$ to $j$ by $M$ if
\[
 (B_N)_{11},(B_N)_{22}\longrightarrow1,\qquad \rho_{ji}(M)>t. \tag{2}
\]
Changing $M$ to $-M$ takes care of a common negative sign. Equivalently, $a^kB_Na^{-k}$ tends uniformly to $I$ for $k/N$ in some neighborhood of $t$. This follows by scaling the two off-diagonal entries by $b^{-k},b^k$. Thus composition and inversion make this an equivalence relation, and the partition can only refine as $t$ increases.

\subsection*{Theorem B \quad Classification of the limits}
Write $P$ for the stationary two-sided extension of the digit process and $T$ for left shift. In particular $P$ is ergodic. For each block $S$ of the partition at $t$, choose a representative $i$, and labels $M_j$ from $i$ to $j\in S$, with $M_i=I$. Define $m_S$ as the image of Haar probability by
\[
 G/\G_S\longrightarrow X^S,\qquad
 g\G_S\longmapsto (g M_j^{-1}\G)_{j\in S},\qquad
 \G_S=\bigcap_{j\in S} M_j^{-1}\G M_j .
\]
This is a finite cover of the representative coordinate, embedded as a closed set in the product. Indeed it is injective by the intersection defining $\G_S$, and proper by the finite covering projection. Put $\nu_t=\bigotimes_S m_S$ with coordinates restored to their original order.
\flag{For $P$-almost every digit sequence $\omega$ with future value $\xi$, simultaneously for all selections and extractions as above,
\[
 \frac1N\sum_{k<N}
 \delta_{(k/N,\,T^k\omega,\,(a^k F_i\G)_{i=1}^r)}
 \ \longrightarrow\ dt\,P(d\omega')\,\nu_t(d\mathbf L).
 \tag{3}
\]
Sums start at zero. Here $dt$ is Lebesgue measure on $[0,1]$. Labels in (2) are unique at every $0<t<1$ for such a sample. Only finitely many changes in $\nu_t$ occur. Values at breakpoints do not affect (3).}
For the unnormalized trajectories, apply the inverses of $D_d$ for the limiting derivatives in each coordinate. This is legitimate by continuity and tightness. A change of representative gives the same measure, either by the group formula or by uniqueness of the limit.

\topic{Plan of proof}
First retain the conditional law of the future digits in every empirical limit. Sections 4--6 show that an ergodic coupling with this property must exhibit either complete independence or a pair on an arithmetic correspondence. The key issue is whether trajectories can spend a positive fraction of time approaching such a correspondence through continually changing rational matrices. Sections 7--8 exclude this by following individual matrices backwards and testing the resulting directions against the digit tails.

Section 9 completes the proof and illustrates the boundary between the two laws. Section 10 gives a bound for the number of exceptional prefixes in arbitrary positive-entropy subshifts. Its proof replaces almost sure martingale averaging by an entropy argument for a finite collection of words.
\section{What survives in an empirical limit}
Use the compact sequence space $\Omega=\{0,\ldots,b-1\}^{\Z}$. Write $p=(\omega_j)_{j\le0}$, $x=x(\omega)=\sum_{j\ge1}\omega_j b^{-j}$ and $\theta_p=\law_P(x\mid p)$. The conditional mass of the realized future word of length $n$ factors into the successive one-step probabilities. By the ergodic theorem its negative logarithm divided by $n$ tends to the positive entropy $h$. Thus $\theta_p$ is atomless almost surely. Ambiguity of expansions has zero mass.

For a tuple $g$ of lattices, $u(x)g$ denotes action in every coordinate. At time $k$ let $g=(a^kF_i\G)_i$ and use the shifted sequence. Put $z=u(-x(T^k\omega))g$. By (1), $z$ differs by left motions tending to identity from the time-$k$ lattices evaluated at the truncated number $\sum_{j=1}^k\omega_j b^{-j}$. The latter are known from the digits through $k$.

\topic{A compact space for the cusp}
Compactify $X$ by the projective line of directions of shortest vectors. More explicitly, append to the one-point compactification coordinate the doubled-angle unit vector of the shortest line multiplied by a continuous cutoff in the shortest length $\lambda_1$. Use cutoff one for $\lambda_1\le1/4$ and zero for $\lambda_1\ge1/2$, and close the graph. The line is unique below length one by the determinant bound. Mahler compactness gives precisely the indicated boundary. Independent vectors have length at least $1/\lambda_1$. Hence bounded families of group elements transport the line at sufficiently deep points, giving a continuous action on the compactification.

Take an empirical limit on any interval $cN\le k<dN$ of positive relative length. It is invariant under $(T,a)$ by telescoping and has digit law $P$ by Birkhoff. The following identity holds in that limit,
\[
              \law(\omega\mid p,z)=\law_P(\omega\mid p),
              \qquad z=u(-x)g.                              \tag{4}
\]
Indeed, for a cylinder $A$ of the next $l$ digits subtract its conditional probability given the infinite past. Multiply this difference at time $k$ by a bounded continuous test in the past and the truncated frames. Along each residue class modulo $l$ these are bounded martingale differences. Azuma's inequality, summed over the prescribed tuples and over at most $(N+1)^2$ intervals, gives a summable bound for deviations larger than $\varepsilon N$, for each fixed $\varepsilon>0$.

\subsection*{Conditional laws and loss of mass}
Use countable dense tests and rational tolerances. Approximate the conditional probability of $A$ in $L^1(P)$ by continuous finite-past functions. Birkhoff applied to each absolute approximation error controls the cost on every interval of positive limiting relative length. The same cost holds in the limit by the digit marginal. Replacing the truncated frames by $z$ is harmless by (1) and compactness. Passing to limits and using a monotone class argument proves (4).

\topic{No mass at the cusp}
For one coordinate let $H(g)=\max(0,-\log\lambda_1(g))$. Its bounded difference $H(ag)-H(g)$ extends continuously to the line of a unit vector $v$ with value $-\log\|av\|$. On the interior any finite invariant law integrates this difference to zero by first truncating $H$ and then using dominated convergence on differences. For a limit on the full interval $[0,N)$ the integral is nonnegative by telescoping and the common compact bound at time zero.

Only horizontal and vertical lines are recurrent for $a$. Given $p,z$ on the boundary, $u(x)$ sends its line to the horizontal for at most one $x$. Thus (4) excludes horizontal mass. The difference on the vertical is $-(\log b)/2$, so there is no vertical mass either. This proves tightness on the full horizon and therefore on all subintervals of positive relative length. The argument applies coordinate by coordinate.

\topic{Ergodic components}
The digit law on almost every ergodic component is $P$ by extremality. Two points with the same $p,z$ are backward asymptotic. Their past digits agree, and the discrepancy in the shears after $j$ backward steps is $O(b^{-j})$. For example, use the quotient of a right-invariant Riemannian metric on $G$. A countable determining family of compactly supported continuous tests in the backward Birkhoff theorem recovers the ergodic component. It follows that the component is measurable given $p,z$, so that conditioning on it preserves (4).

In the presence of a fixed additional mark one includes it in the conditioning and the backward averages. The same reasoning works if the source is initially a stationary mixture of ergodic laws of positive entropy. Its own component is measurable from the past by the backward theorem. The source on a component of the joint system is that ergodic law, with the same conditional future kernel. This observation will be used in Section 10.
\section{Finding a stable displacement}
Let $\lambda$ be any ergodic $(T,a)$-invariant probability on $\Omega\times X^r$ projecting to $P$ and satisfying (4). Write
\[
 v(w)=\left(\mat{1}{w_i}{0}{1}\right)_{i=1}^r,
 \qquad U(w)=(u(w_i))_{i=1}^r,\quad w\in\R^r .
\]
We first construct a coupling of $\lambda$ with itself, over exactly the same entire source, such that $g'=v(w)g$ for a finite random $w$ with $\PP(w\ne0)>0$.

\topic{A record of returns}
The lattice marginal is nonatomic since $x$ given $p,z$ is diffuse and stabilizers are discrete. Take a small positive-mass relatively compact chart $K$ in $X^r$ with bounded lifts and inverses. At each visit record the gap $l$ from the previous visit and the integer tuple $\gamma$ such that the chosen lifts satisfy
\[
                 G_{\rm now}=a^l G_{\rm prev}\gamma .
\]
The conditional mean return gap at visits is finite by Kac's formula. Its entropy is finite by comparison with a geometric distribution, and there are at most $\exp(O_K(1+l))$ choices for $\gamma$ by matrix norms. Also record a partition of $K$ into disjoint positive-mass subcells with lift diameters tending to zero and masses at most $2^{-j}$ for cell $j$, plus a remainder. Such cells can be chosen successively using nonatomicity, keeping positive mass in reserve. With a dummy off $K$ the record $R$ has finite entropy.

Take two independent samples conditionally on the full source and the records at times $0,1,\ldots$. At common future visits the ratio of the two lifts evolves by conjugation by powers of $a$. Boundedness forces the lower entries to vanish. The diagonal entries equal one by recurrence to all the small cells. Transporting back from the first visit gives exactly an upper shear, measurably chosen from the lifted ratio.

\topic{Suppose this coupling is trivial}
Then $g$ is determined by the source and future record, so $R_{-1}$ is determined too. With $W_N=(\omega_1,\ldots,\omega_N)$ this implies
\[
                   \HH(R_0,\ldots,R_N\mid W_N)=o(N).       \tag{5}
\]
Indeed expand backwards, retaining for each interior term only the next $l$ records and the source within $l$ places. The bound per interior term tends to zero as $l\to\infty$ by convergence of conditional entropies for a finite-entropy variable. The ends cost $O(l\HH(R))$.

\subsection*{Three futures recover the recentered frame}
Given $p,z$, draw three independent future digit sequences with the conditional law in (4). Each gives a sample of $\lambda$ by $g=u(x)z$. For the resulting list $W$ of three length-$N$ words, conditional independence gives
\[
 I(W\,;\,p,z)\le 3\big(\HH(W_N)-Nh\big)=o(N).
\]
Here $I$ denotes mutual information and $h$ is the source entropy. All three record strings together cost $o(N)$ conditional on $W$ by (5).

On a fixed compact set of $z$, lift $z$ on finitely many disjoint Borel pieces with bounded lifts $Z$ so close within each piece that $\|Z'Z^{-1}-I\|<1/2$ in each factor. Quantize in an ambient Euclidean grid of mesh $b^{-N/2}$ with a single overflow symbol outside the compact set. Call this record $Q_N$. We prove $\HH(Q_N)=o(N)$ for every such fixed compact set.

Fix $\varepsilon>0$. With probability at least $1-\varepsilon-o(1)$ the three future values are pairwise separated by some $\delta>0$, all three first visits occur by a fixed $L$, and all have a visit between $N/2$ and $N$. This uses conditional atomlessness and ergodicity. Include the piece or overflow marker and, on success inside the compact, the first-visit corrections from $a^j u(x)Z$ to the chosen lifts. There are finitely many possibilities depending on $L$ and the compact set.

Compare two successful realizations with identical code, including words and records. In each factor put $M=Z'Z^{-1}$ using its two component lifts. At the last visit $j\ge N/2$ for each probe all right corrections cancel. Thus $G'_jG_j^{-1}=a^j u(x') M u(-x)a^{-j}$. Boundedness gives
\[
  |[u(x')M u(-x)]_{21}|\ll_K b^{-N/2}.
\]
The two $x$ values for that probe differ by at most $b^{-N}$. Replacing $x'$ by $x$ yields the polynomial
\[
           M_{21}+(M_{11}-M_{22})x-M_{12}x^2 .
\]
Interpolation at the three separated values bounds the traceless part of $M$ by $O_\delta(b^{-N/2})$. The determinant leaves two possible signs and the chart excludes the negative one. Hence $M=I+O_\delta(b^{-N/2})$.

Only boundedly many cells remain on success. Use $\HH(Q_N)=I(Q_N\,;\,W)+\HH(Q_N\mid W)$, with the first term bounded by the information above. The records, auxiliary labels and one success flag bound the second term by $o(N)+O_\varepsilon(1)+(\varepsilon+o(1))O(N)$ since the range of $Q_N$ has logarithm $O(N)$. Let $\varepsilon$ decrease to zero.

\subsection*{The entropy contradiction}
Let $\nu$ be the lattice marginal. Fix a finite partition of $X^r$ with $\nu$-null boundaries. Given $Q_N$ outside overflow, use a representative $\widehat z$ of its cell and predict the name of $a^{-j}g$ by that of $a^{-j}\widehat z$. In the quotient metric the error in the points for $0\le j\le N/3$ is
\[
                 O(b^{-j}+b^{j-N/2}).
\]
The first term comes from $u(x)$ and the second from conjugating the lift error. By stationarity and the boundary condition, the mean probability of symbol error tends to at most the overflow probability. To see this, first fix a boundary neighborhood and discard a bounded number of early times, then shrink the neighborhood.

For $l$ symbols in an alphabet of size $D$ and average error probability $\epsilon$, the conditional entropy given their predictions is at most
$l(H_2(\epsilon)+\epsilon\log D)$, by the chain rule, the entropy of error flags and concavity. Apply this bound with $\HH(Q_N)=o(N)$ and then exhaust by compact sets. Every such partition has zero entropy rate for the lattice process.

\topic{Zero entropy and agreement of pasts}
Choose a countable separating family of balls with $\nu$-null boundaries such that for each ball the probabilities of distance to its boundary sphere at most $C b^{-j}$ are summable over $j$, for every positive integer $C$. For each center this holds for almost every radius by integration in the radius, using the bound $2Cb^{-j}$. Use a countable dense set of centers and a dense choice of radii. Equivalently one can use the radial inequalities $|d(g,g_0)-R|\le C b^{-j}$ directly.

Take two draws over the same $p,z$ as above. Their backward orbits have distance $O(b^{-j})$. For each binary ball partition their backward names eventually agree almost surely by Borel--Cantelli. Zero entropy makes the present binary symbol a measurable function of its entire strict past. On a common conull set for both samples this holds at every integer time. Hence agreement propagates from a sufficiently remote past to the present, for each ball separately. The separating family forces the two lattice tuples to agree.

This is impossible. Conditional on $p,z$ the two values $x$ are independent and diffuse, and the set of shear differences fixing $z$ is discrete. We have proved the existence of the stated nontrivial upper-shear coupling. \done
\section{Turning separation into invariance}
We show that $\lambda$ is invariant under $(\omega,g)\mapsto(\omega,U(tw_*)g)$ for all $t\in\R$ and one fixed nonzero $w_*\in\R^r$. We give the conditional-measure details since the pair coupling need not be absolutely continuous.

\topic{Measures along the full lower shear group}
Lift $\lambda$ by counting all representatives in $G^r$ of each lattice tuple. This gives a locally finite measure. Disintegrate over the full source and the left orbit of the subgroup $U(\R^r)$ in $G^r$. These orbits are the fibers of a smooth quotient by a closed subgroup. One may first multiply by a strictly positive continuous integrable weight to disintegrate a finite measure, then divide out the weight on the fibers. The resulting nonzero Radon measures are defined up to positive scalars.

Center coordinates at the chosen lift $G_0$ using $v\mapsto U(v)G_0$. Denote the resulting measure class up to scalar by $\sigma(\omega,g)$. The counting lift is preserved by right multiplication by $\G^r$ and the lifted dynamics. Uniqueness of disintegration, taking all countably many right translations and iterates simultaneously, yields a conull set where the centered class is independent of the lift and
\[
 \sigma(T\omega,ag)=(b\,\mathrm{id})_*\sigma(\omega,g),\qquad
 \sigma(\omega,U(v)g)=(\tau_{-v})_*\sigma(\omega,g),\quad \tau_y(t)=t+y.
\]
The second equation holds whenever both points are good and over the same source. Choose their lifts on the very same orbit. The conditional fiber measure is then literally the same before recentering. This is stronger than an assertion for almost every displacement.

The class is a function of $p,z$ alone. Lift the law of $(p,z)$ by counting representatives, disintegrate along $U$, adjoin the independent future given $p$ by (4), and shear by $u(x)$. This produces the counting lift of $\lambda$. The orbit and the centered coordinates of its measure are unchanged because the shears commute.

The origin is in the support almost surely. Normalize each class by integrating a fixed nonnegative continuous compactly supported bump positive near zero to one. In the vague topology these representatives form a standard Polish space, since the support condition is a countable intersection of open tests. Dilations by positive numbers act continuously after normalization. For translations one can compare nonzero Radon measures up to scalar directly.

\subsection*{A fresh future gives a line of symmetries}
Move the coupling of Section 4 forward $n$ steps. It still has both marginals $\lambda$ and its relative displacement is $v(b^{-n}w)$. At this intermediate time let $p,x_0$ be the common past and future value. Recenter both points to obtain
\[
 z'=u(-x_0)v(b^{-n}w)u(x_0)z.
\]
Replace the future by a common new draw given $p$, independent of the old data, with value $x$ and sequence $\omega$. Both resulting points have law $\lambda$ by (4). Move both forward $n$ further steps. Their relative matrix is
\[
 a^n u(x-x_0)v(b^{-n}w)u(x_0-x)a^{-n}.
\]
It differs in probability from $U(Q(x))$, where $Q(x)=-(x-x_0)^2w$, by a quantity tending to zero. Indeed the diagonal errors are $O(b^{-n}|w|)$ and the upper entries are $b^{-2n}w$. The initial law of $w$ is fixed.

Take a joint subsequential weak limit retaining $p,x_0,w,x$, the two final points including their common shifted source, and their centered classes $M,M'$. Tightness follows from fixed or compact marginals. Each final point with its class has exactly its stationary graph law, so the limit stays on that measurable graph and its conull good set. For either endpoint, the class before the final propagation depends only on the past and its recentered point. Thus the two final classes, obtained by dilation by $b^n$, are measurable before refreshing the future.

Consequently in the limit the conditional law of $x$ given $p,x_0,w,M,M'$ is $\theta_p$. This follows by approximating the kernel against each continuous test by a continuous function of $p$ in $L^1$ of its fixed marginal. One must leave the final shifted source out of this conditioning. The endpoint relation and change of center imply, projectively,
\[
                 M'=(\tau_{-Q(x)})_*M
                 \quad\text{for }\theta_p\text{-almost every }x .
\]
On the positive probability event $w\ne0$, differences of these displacements generate a dense subgroup of $\R w$. Indeed the quadratic image of a diffuse law is diffuse on that line, whereas a proper closed subgroup of the line is discrete. Continuity and closedness of proportionality between nonzero Radon measures give projective translation invariance along the entire line.

\section{Which couplings survive?}
For a centered class $M$ the set of vectors $v$ for which $(\tau_{tv})_*M$ is proportional to $M$ for every $t$ is a vector subspace. The factor of proportionality is $\exp(t\ell(v))$ for a linear functional $\ell$ on this subspace, by continuity and the translation law. Both quantities are measurable. For instance their graph is the closed subspace of $(v,c)$ satisfying the equalities with factor $\exp(tc)$ on rational $t$ and a countable determining family of tests. Intersections with compact boxes can be tested by minimizing a continuous sum of bounded errors.

Dilation leaves the vector subspace fixed and divides $\|\ell\|$ by $b$. The final class has the original stationary distribution. By ergodicity the subspace is deterministic and, by Section 5, nonzero. Stationarity forces $\ell=0$. Fiber integration in the counting lift, then descent, gives the claimed invariance of the full joint law.

\topic{The joining alternative}
Call two lattices related if, for lifts $G_1,G_2$, $G_2 M G_1^{-1}=I$ for some $M\in\C$. This is independent of the lifts. We claim that either
\[
                 \lambda=P\otimes m^{\otimes r}
\]
or some pair is related almost surely.

For one coordinate, disintegrate over the source to get lower-horocycle invariant probabilities $\nu_\omega$ almost surely. Use a countable dense subgroup first. For any such probability $\zeta$, $(a^n)_*\zeta\to m$. Indeed smooth first along the lower shears, which leaves $\zeta$ unchanged, then on the left in a small neighborhood of identity in the upper triangular subgroup. The resulting probability is absolutely continuous by local product coordinates. Its translates converge to Haar by Howe--Moore mixing and $L^1$ approximation. The upper triangular perturbations stay uniformly small under forward conjugation. Test on continuous compactly supported functions and shrink the perturbation. Since $\nu_{T^n\omega}=(a^n)_*\nu_\omega$ has fixed distribution, it equals $m$ almost surely.

Proceed by induction. All coordinate projections with source inherit (4) and ergodicity. Unless a pair is already related, assume every proper projection with source is product. If the vector $w_*$ has proper support, the product Haar law there is ergodic under its flow by mixing of each nonzero horocycle action. Disintegrating over the source and the fixed coordinates now gives this same Haar product almost surely by extremality. This proves independence in that case.

\subsection*{Eliminating a time shift in a joining}
Suppose every entry of $w_*$ is nonzero and $r\ge2$. Decompose the lattice marginal into ergodic measures for the one-parameter shear. Each proper projection on almost every such component is product Haar, again by mixing. Ratner's measure classification gives a homogeneous probability on a closed finite-volume orbit of a connected subgroup containing that shear.

The Lie algebra projects onto every proper subproduct. Otherwise the projected orbit has measure zero by smooth local parametrizations. For $r\ge3$ this forces the full Lie algebra. Indeed the kernel of projection dropping the last factor is an ideal in that last simple factor, hence either full or zero. In the zero case the last coordinate is a surjective Lie homomorphism from a direct sum of simple factors. It factors through exactly one factor, contradicting surjectivity on this pair. For $r=2$ the only additional case is a graph automorphism. If the lattice marginal is product, it is ergodic under the shear, and disintegration over the fixed source gives the asserted independence.

For a pair put $\theta=w_{*,2}/w_{*,1}$. A graph automorphism of $\mathrm{sl}_2(\R)$ carrying the first lower generator to $\theta$ times itself is conjugation by
\[
 H_c=u(c)\diag(1,\theta)/\sqrt{|\theta|},\qquad c\in\R .
\]
This follows from $\operatorname{Aut}(\mathrm{sl}_2(\R))=\mathrm{PGL}_2(\R)$ and the centralizer of the lower generator. The graph orbit has finite volume only if the two pulled-back lattice stabilizers are commensurable. Their intersection is a lattice in each, hence of finite index. Equivalently, on the orbit
\[
              G_2=H_c G_1 M,\qquad
 M\in\C^\pm=\{M\text{ proportional to a rational matrix},\ |\det M|=1\}.       \tag{6}
\]
Indeed a commensurator of $\G$ preserves the set of parabolic fixed points $\mathbb P^1(\Q)$, unchanged by passage to finite index. Its images of three distinct rational points determine a rational projective map.

The event (6) for some $c$ is measurable by countable choices of $M$ and measurable lifts. For Haar-almost every first lattice the parameter is unique. Two distinct choices would conjugate a nonidentity lower unipotent into $\C^\pm$ by $G_1$, forcing $G_1^{-1}\R e_2$ to be a rational line. The event is $a$-invariant and $a$ multiplies $c$ by $b$. If it has positive probability it is conull by ergodicity and $c=0$ by stationarity.

Finally use lifts $Z_i$ of $z_i$ in (4). Equation (6) gives $Z_2=u((\theta-1)x)H_0 Z_1 M$ for a countable choice of $M$. A diffuse $x$ forces $\theta=1$, so $M^{-1}\in\C$ witnesses the relation. This proves the alternative. \done
\section{Testing a moving rational matrix}
Fix two indices $i,j$, a double coset $\D=\G M_0\G\subset\C$ and a compact region $K\subset X^2$. For any $M\in\D$ put
\[
 B_k(M)=a^k F_j M F_i^{-1}a^{-k},\qquad
 C_k(M)=B_k(M)-\tfrac12\tr(B_k(M))I .
\]
Here $N$ is suppressed and subscripts denote observation times, so $B_0(M)$ is the matrix called $B_N$ in Section 2. Use the maximum entry norm. For any fixed $R<\infty$ the following property holds almost surely, uniformly over the prescribed families.

\flag{As $L\to\infty$ and $\varepsilon\downarrow0$, the upper limiting fraction of times $0\le k<N$ satisfying all the following conditions tends to zero. The pair belongs to $K$ and there is a label $M\in\D$ with
\[
 \|B_k(M)\|\le R,\qquad
 \|C_k(M)\|\ge L b^{-k},\qquad
 |(C_k(M))_{21}|\le\varepsilon\|C_k(M)\|.                \tag{7}
\]}
It suffices to work with a countable compact exhaustion, integer radii, integer $L$ and rational tolerances, so there is no exceptional-set dependence on these choices.

\topic{A bounded list at the start of the cylinder}
Compute the same matrices at $\xi_k=\sum_{j=1}^k\omega_j b^{-j}$, using hats. A witness forces the pair there into a fixed larger compact set and $\|\widehat B_k(M)\|\le R'$ by (1). There are uniformly boundedly many such labels at the cylinder start. In fact bring both lattice bases into bounded charts by right integral changes of basis. The label is then multiplied on the left and right by integral matrices in $\G$. This permutes the same double coset, and the transformed labels are bounded. The count is uniform by discreteness.

Enumerate these labels measurably using the digits through $k$. With $t=x(T^k\omega)$ the expansion (1) gives
\[
 C_k(M)=u(t)\widehat C_k(M)u(-t)+O_R(b^{-k}).
\]
Importantly the error is in the full matrix norm before division by the traceless norm. For large $L$ a witness therefore has $\|\widehat C_k(M)\|\gg_R Lb^{-k}$. Normalize this last traceless matrix to norm one. The lower entry after conjugation has to be small.

\subsection*{Why the exceptional directions are rare}
Write the normalized matrix as $\mat{\alpha}{\beta}{\gamma}{-\alpha}$. A necessary condition for (7) is
\[
          |\gamma+2\alpha t-\beta t^2|
                     \le C_R(\varepsilon+L^{-1}).             \tag{8}
\]
The coefficient vectors range in a compact set avoiding zero. For any fixed $l$ and sufficiently small right-hand side, every such sublevel set in $[0,1]$ is covered by a bounded number, independent of $l$, of length-$l$ digit cylinders. Indeed any limiting polynomial is nonzero and has at most two roots. A compactness argument places all small values within intervals of radius $b^{-l}$ about at most two points. Including adjacent cylinders handles endpoints.

The resulting bounded lists of allowed words depend only on the prefix through $k$. The conditional probability of a hit given all digits through $k$ is at most a fixed multiple of
\[
          m_l(p(T^k\omega))=\max_{A\text{ length }l}
                 P(A\mid p(T^k\omega)),
\]
where $A$ is a cylinder of the next $l$ digits at that time. The actual fraction of hits differs from the averaged conditional probabilities by $o(1)$ for fixed $l$, by the same residue-class martingale bound and subexponential union bound as in Section 3. Use Birkhoff for $m_l$, then let $l$ grow. Its integral tends to zero by diffuse conditional futures and dominated convergence. This proves (7) in the stated sense. \done

\topic{The obstruction that remains to exclude}
A pair in the support of a limiting arithmetic joining need not have arisen from a fixed rational label in the original frames. As bases change, the labels can become arbitrarily large integral matrices even for the diagonal joining. Discreteness inside one compact chart alone gives no uniform control of labels at time zero.

For a fixed double coset, the test for the correspondence is exactly $B_k(M)=I$ for some label from that coset. This defines a closed set of pairs. In convergent local lifts a bounded comparison has only finitely many possible labels. If the joint empirical law of a pair on a time interval converges to a law charging that closed set, there is a positive fraction of times on a subsequence with a label satisfying $\|B_k(M)-I\|=o(1)$ uniformly there. To see this, for each positive tolerance use the open set defined by strict inequality for some label. Its lower limiting fraction is bounded below by the mass of the correspondence. Now diagonalize over tolerances.

\section{Excluding spurious correspondences}
Choose a closed time interval $J\subset(0,1)$ of positive length strictly inside an interval with constant partition in (2). Let $i,j$ be in distinct blocks there. Suppose a subsequential empirical limit for $k/N\in J$ charges an arithmetic correspondence. By countability fix a double coset with positive mass. As just shown, for a positive fraction of indices $l$ we can choose $M\in\D$ depending on $l,N$ with $B_l(M)=I+o(1)$ uniformly. Write
\[
 B_0(M)=\mat{A}{\beta}{\gamma}{D},\qquad
 B_k(M)=\mat{A}{b^{-k}\beta}{b^k\gamma}{D}.
\]

We must have $|\beta|\to\infty$ uniformly on these indices. Otherwise all of $B_0(M)$ is bounded along a subsequence, since $b^l\gamma=o(1)$ and the diagonal converges to one. The frames at zero lie in a fixed compact set. Thus $M$ is constant after extraction, and $\rho_{ji}(M)\ge\min J$. This joins the two indices just to the left of $\min J$ within the same interval, a contradiction.

Put $s=\lfloor\log_b|\beta|\rfloor$, $d=l-s$. Both $s$ and $d$ tend uniformly to infinity. All $B_k(M)$ are bounded by a fixed constant for $s\le k\le l$. For $s\le k\le s+d/3$,
\[
 b^k\|C_k(M)\|\ge b^s,\qquad
 \frac{|(C_k(M))_{21}|}{\|C_k(M)\|}
 \le |b^l\gamma|\, b^{2k-l-s}\le o(1)b^{-d/3}.           \tag{9}
\]
Choose disjoint integer intervals $[s,l]$ greedily from the largest remaining right endpoint, discarding the right endpoints it covers. Their total number of integer times is at least the original number of selected endpoints. Thus the initial thirds in (9) alone occupy a positive fraction of the full horizon. By tightness in Section 3 one can impose a fixed compact restriction on the pairs at a cost smaller than half that fraction. This contradicts (7), first taking fixed tolerances and then tightening them.

This proves that distinct blocks cannot acquire a related pair in a limit. The large factor $b^s$ in (9) is what permits division by a shrinking traceless norm despite the first-order error in (1).

For clarity, the selection takes place on the full horizon even when the visits were selected in $J$. No assertion about tightness on an individually chosen short backward interval is needed. The common compact restriction is imposed only after adding the lengths of the disjoint intervals. \done

\section{From pairs to the full product}
First note that any two labels satisfying (2) for the same pair and $t$ agree. On a common interval of positive relative length both comparisons tend uniformly to $I$. By tightness choose times there when the pair is in a fixed compact set. Changing to bounded lifts as in Section 7 places both corrected labels in fixed finite sets, one per double coset. Their difference tends to zero by the bounded frame changes in those charts, so they coincide. Undoing the same corrections proves equality of the original labels. For each pair the times of relation form an initial interval and the label, when present, stays fixed. There are finitely many breakpoints.

On a closed interval $J$ as in Section 8 take any empirical limit with the source. It is an invariant probability satisfying (4). In the projection onto one representative per block, Section 8 rules out all arithmetic pairs. Passing to ergodic components preserves these exclusions and (4). Section 6 therefore gives product Haar on the representatives, independently of the source.

For the other indices, (2) puts the limit on the closed embedded covers of Section 2. More explicitly, on the whole interval the $j$th lattice in the block of $i$ differs from $a^k F_i M_j^{-1}\G$ by left multiplication tending uniformly to the identity. Identify the supported limit with a law on the product of those covers and the source. The projection to the representative coordinates has finite fibers, with uniform conditional law on the fibers for the product of the Haar lifts. Thus any lift of the product law is absolutely continuous with respect to the product Haar lift times $P$. The latter is ergodic by mixing of $a$ on each finite cover and ergodicity of $P$. An invariant absolutely continuous probability must coincide with it.

This proves the assertion on every such $J$. Subdivision, with arbitrarily small intervals deleted around the finitely many endpoints, yields (3) by testing continuous functions, first on compact sets by tightness. This proves Theorem B. \done

\topic{A shrinking translation}
For $f_1(v)=v$, $f_{2,N}(v)=v+\delta_N$ with $\delta_N\to0$, a fixed label satisfying (2) must in the limit fix $\xi$ projectively. Outside the countable set of real roots of nonzero rational polynomials of degree at most two, only a scalar label does so. The positive diagonal convention leaves $I$. Its comparison matrix is $u(\delta_N)$ with exponent $\rho$ of Section 1. This gives exactly the two stated portions of the limiting measure.
\subsection*{Rational relations give exactly the blocks}
For fixed functions the comparison matrices at time zero are constant. If (2) holds then the lower entry is zero. Removing the diagonal and sign normalizations, this equation reads
\[
 C-D_0y+z(A-B y)=0,\qquad y=f_i(\xi),\quad z=f_j(\xi),
\]
where $\mat{A}{B}{C}{D_0}$ is an invertible rational matrix. Thus $z=(D_0y-C)/(A-By)$. Conversely suppose a fixed such rational relation holds at $\xi$. Except at a countable set of isolated zeros it holds to first order at that point. Indeed a differentiable function vanishing on a sequence accumulating at a zero has derivative zero there. We may discard all isolated zeros for every rational relation by nonatomicity. Consequently
\[
 \frac{f_j'(\xi)}{f_i'(\xi)}=\frac{A D_0-B C}{(A-B y)^2}.
\]
Put $M_0=\mat{A}{B}{C}{D_0}$, $d_i=f_i'(\xi)$, $d_j=f_j'(\xi)$. The label
\[
       M=\pm J_{d_j}\frac{M_0}{\sqrt{|\det M_0|}}J_{d_i}
\]
has determinant one by the sign of the derivative ratio. The comparison $F_j M F_i^{-1}$ is upper triangular and its first diagonal entry has absolute value one by the displayed derivative formula. Choose the sign to make it one. Then the second diagonal entry is one as well. This gives (2) throughout $(0,1)$.

Every block of size at least two gives a singular pair law compared with independent Haar coordinates, since the finite covering has finite fibers over the first coordinate and Haar has no atoms. Applying the fixed normalizations or their inverses preserves singularity. This proves both directions of Theorem A. \done

\topic{A sharp restriction on universal families}
The subexponential family budget cannot be enlarged universally. Suppose budgets exceed $e^{cN}$ infinitely often for some $c>0$. At those horizons take a grid of $\lfloor e^{cN}\rfloor$ translations around the circle. For every $\xi$ one can select a translation so the translated value $y$ is within $O(e^{-cN})$ of an integer $m_0$. For fixed $0<\alpha<\beta<\min(1,2c/\log b)$ the vector $(1,-m_0)$ after applying $a^k u(y)$ has norm tending uniformly to zero on $\alpha N\le k\le\beta N$. This contradicts tightness already in one coordinate. The obstruction uses functions with uniformly bounded values and derivative one.
\section{Exponential loss for exceptional prefixes}
\textbf{Theorem C.} Let $Y$ be any closed forward shift-invariant set of one-sided base-$b$ digit sequences with topological entropy $h_0>0$. Let $f_1,\ldots,f_r$ be fixed real analytic functions on a neighborhood of $[0,1]$, with nonzero derivatives on $[0,1]$. Assume no rational fractional-linear relation between a pair holds identically. For each weak neighborhood $\mathcal V$ of $m^{\otimes r}$ in the space of probabilities on $X^r$ there is $\kappa>0$ such that, for all large $N$, at most $e^{(h_0-\kappa)N}$ prefixes $w$ in the length-$N$ language $\mathcal L_N(Y)$ admit even one extension in $Y$ coding a point $\xi$ for which
\[
             \frac1N\sum_{k<N}\delta_{(L_k(f_i(\xi)))_{i=1}^r}\notin\mathcal V .
\]
 The set with infinitely many such failures has Hausdorff dimension at most $(h_0-\kappa)/\log b$ by cylinder covers. The gap depends on the neighborhood. In particular this gives exponential deviation bounds for Lebesgue measure by taking the full shift. The claim does not assert such a probability bound for every stationary source.

\topic{Near-maximal word collections}
Suppose instead along a subsequence there are $\exp(h_0N-o(N))$ bad words. Choose one bad extension per word and take the uniform probability on them. We can retain a fixed positive fraction on which the average of one bounded continuous test differs from its proposed integral by a fixed amount in the same direction. Indeed a weak neighborhood contains a neighborhood defined by finitely many such tests. Include an arbitrary fixed past before the words. Always use the chosen coding's prefix sum $\xi_k$ so that $\xi=\xi_k+b^{-k}x(T^k\omega)$ even for the tail consisting entirely of digits $b-1$. Formula (1) holds up to both endpoints of the cylinder.

Let $K$ be a uniform integer in $[0,N)$ independent of the word. At time $K$ retain the shifted digit sequence, the normalized lattice tuple, and $d=(f_i'(\xi))_i$, which is a constant mark along each trajectory. Take a distributional limit in the compactification. It is shift-and-diagonal invariant by telescoping, with stationary source supported on the two-sided extension of $Y$. The next page shows that the source has maximal entropy and that arbitrary compact marks predictable at time $K$ carry no additional information about the future given the past in the limit.

\subsection*{Conditional independence under word counting}
Let $W_K$ be any mark in a fixed compact metric space determined by $K$ and the digits through $K$. Several such marks may be grouped as one. In any joint limit with this mark, for each fixed $l$ the entropy of the next $l$ digits conditioned on the full past and $W_K$ is at least $lh_0$.

Indeed, before passage to the limit, condition on the time and the entire prefix. The chain rule gives the lower bound
\[
 \frac1N\sum_{k=0}^{N-l}
 \HH(\omega_{k+1}^{k+l}\mid\omega_1^k)
 \ \ge\ \frac{l}{N}\HH(\omega_1^N)-O(l^2\log b/N)
 \ =\ lh_0-o(1).
\]
Here the initial word has entropy $h_0N-o(N)$, and each interior one-step conditional entropy occurs $l$ times. Conditioning on just a finite shifted past and a finite quantization of the mark can only increase the bound. Choose continuity partitions for the limiting mark law, closed under successive refinement and generating the Borel sets. Pass to the limit for these finite partitions and then increase their resolution and the length of past. This proves the claimed lower bound.

The unmarked stationary entropy rate is at most $h_0$ by counting allowed words. Thus all the inequalities at the full past are equalities. In particular, adding the mark leaves the entire conditional future law unchanged, and the stationary source has entropy $h_0$. By the ergodic decomposition formula for entropy, almost every ergodic component has entropy $h_0$ as well. The conditional futures are diffuse almost surely.

\topic{Consequences for the lattice process}
Take as marks the frames at the prefix start after $K$ steps in the compactification and the derivative vector at the prefix start. Equation (1) identifies their limiting values as $z$ and $d$. This yields (4) even with $d$ included. The no-escape proof in Section 3 applies by averaging the telescoping height inequality over the chosen words. The resulting limit is an interior probability. In particular compact restrictions can be imposed with arbitrarily small loss in expected time fraction. On ergodic components the derivative mark is fixed, and the argument of Sections 4--6 applies with the component source.

The estimate (7) holds in expected fraction under this word law. To see it, store the bounded list of normalized traceless matrices of Section 7 at the prefix start, padding with dummy symbols from an isolated point. This is a compact predictable mark. If the estimate failed, extract a single diagonal subsequence along which $L_j\to\infty$ and $\varepsilon_j\downarrow0$ simultaneously and pass to a joint limit. Equation (8) and closedness would force a listed nonzero polynomial to vanish at the future value with positive probability. Conditional independence and diffuse tails preclude this.

\subsection*{Why a fixed matrix cannot survive}
Suppose the joint limit charges a related pair. As in Section 8, for a fixed double coset there is a positive expected fraction of times $l$ with labels and $\|B_l(M)-I\|=o(1)$, after diagonal extraction. Discard times $l<\alpha N$ for small fixed $\alpha>0$, keeping a positive fraction.

For any fixed bound on $|\beta|$ in Section 8, only finitely many labels can occur, since the initial frames are in a fixed compact set. For one such $M$, the initial lower entry as a function of $v$ is
\[
             \psi(v)=[F_j(v)M F_i(v)^{-1}]_{21}.
\]
This is real analytic on a neighborhood of the compact interval. It is not identically zero by the hypothesis on fractional-linear relations. If it has zeros, they form a finite set and are of some finite maximum order $m_0$. The necessary inequality $|\psi(\xi)|\le b^{-\alpha N}$ then places $\xi$ within $O(b^{-\alpha N/m_0})$ of this finite set, by Taylor expansion and compactness. If there are no zeros, the inequality is eventually impossible.

Thus for some $\delta>0$ only boundedly many prefixes of length $\lfloor\delta N\rfloor$ are possible. Each has at most $|\mathcal L_{N-\lfloor\delta N\rfloor}(Y)|=\exp((1-\delta)h_0 N+o(N))$ continuations of length $N$. The selected word law gives these words probability tending to zero. This argument works for each fixed bound on $|\beta|$. Increase that bound sufficiently slowly to discard a vanishing fraction in expectation.

The remaining visits satisfy $s,l-s\to\infty$ uniformly. For each word apply the disjoint-interval selection of Section 8. Its deterministic bound persists after taking expectations. Average tightness permits a fixed compact restriction with arbitrarily small expected loss. Equation (9) now contradicts the expected version of (7).

There is therefore no related pair on almost every ergodic component. Section 6 gives product Haar on each, also after undoing the normalizations since the derivative mark is fixed there. This contradicts the selected signed discrepancy of the test after averaging over $K$ and the words. It proves Theorem C. \done

\topic{An explicit instance}
For a fixed irrational $\alpha$, Theorem C applies to $v,v+\alpha$ on every such subshift. It bounds the number of prefixes with even one extension having a specified excess or deficit of simultaneous square hits as in Section 1. The square-hit set has product-Haar-null boundary, so each fixed tolerance contains a weak neighborhood of the predicted law.
\subsection*{Scope of the claim and sources}
\topic{What the comparison measures}
Here simultaneous means the same diagonal time in every lattice. Rational relations can preserve a finite-to-one dependence even when the marginal statistics of each trajectory are Haar. Conversely the proof aims to exclude every other dependence, including higher-order dependence that would be invisible in pair frequencies alone. The conclusion concerns empirical distributions along scales. It does not assert independence from time to time or independence of continued fraction digits at equal digit indices.

The source is required to have positive entropy. In the zero-entropy case the conditional future may be a point, defeating both the three observations of Section 4 and the polynomial test of Section 7. A periodic digit process already prevents a universal Haar conclusion. The argument gives no effective bound for the entropy gap in Theorem C.

\topic{Companion verification}
The mathematical arguments use the results cited below. The companion Python checks test finite identities. The Lean files are uncompiled drafts. Theorems A--C have no formal proofs in the release.

\section*{References}
{\small
M.\ Einsiedler, L.\ Fishman and U.\ Shapira. \arc{0908.2350}{Diophantine approximations on fractals}. \emph{Geom. Funct. Anal.} 21 (2011), 14--35. Single-coordinate orbit density and continued-fraction patterns for positive-entropy $\times b$-invariant measures (Corollary 1.10).

M.\ Hochman. \arc{2609.21481}{Dense times-$b$ orbits from times-$a$ invariant sets and measures, in zero entropy}. September 2026. Problem 1.8 frames the zero-entropy single-coordinate Gauss-orbit question, which lies outside this paper.

R.\ Howe and C.\ Moore. \href{https://doi.org/10.1016/0022-1236(79)90078-8}{Asymptotic properties of unitary representations}. \emph{J. Funct. Anal.} 32 (1979), 72--96. Used for mixing on lattice quotients, including finite covers.

M.\ Ratner. \href{https://annals.math.princeton.edu/1991/134-3/p02}{On Raghunathan's measure conjecture}. \emph{Ann. of Math.} 134 (1991), 545--607. Used for one-parameter unipotent invariant ergodic probabilities in Section 6.

C.\ L.\ Siegel. \href{https://doi.org/10.2307/1969027}{A mean value theorem in geometry of numbers}. \emph{Ann. of Math.} 46 (1945), 340--347. Used in the primitive form in Section 1.

D.\ Simmons and B.\ Weiss. \arc{1611.05899}{Random walks on homogeneous spaces and diophantine approximation on fractals}. \emph{Adv. Math.} 351 (2019), 266--294. Pointwise genericity for fractal distributions.

O.\ N.\ Solan and A.\ Wieser. \arc{2301.10671}{Birkhoff generic points on curves in horospheres}. Background on curves with Lebesgue parameter.
}

\appendix\section{Conditional laws and limits}
\topic{The cost of three probes in Section 4}
Write $Y=(p,z)$ and $W=(W^1,W^2,W^3)$ for the three length-$N$ probes. Given $Y$, these words are independent with the source kernel. By stationarity and the chain rule,
\[
  \HH(W\mid Y)=\sum_{i=1}^3\HH(W^i\mid Y)=3Nh,
  \qquad \HH(W)\le 3\HH(W_N).
\]
This gives the information bound even though the three words need not be independent without conditioning. If $R^i$ denotes the record string for probe $i$, then
$\HH((R^i)_i\mid W)\le\sum_i\HH(R^i\mid W^i)$.
Each summand uses only the single-probe marginal in (5). For three interpolation nodes separated by $\delta$, each Lagrange denominator has modulus at least $\delta^2$. The coefficients of its numerator are bounded by $1,2,1$ because the nodes belong to $[0,1]$. Thus if the three residuals are at most $e$, the coefficients have respective bounds $3e/\delta^2,6e/\delta^2,3e/\delta^2$.

\topic{What passes to the limit in Section 5}
Normalize the centered measures using the bump of Section 5 and use the vague topology. Write $Y_n=(p,x_0,w,M,M')$ before taking the limit. For bounded continuous $H$ and continuous $q$ on $[0,1]$, the refresh construction gives
\[
 \mathbb E[H(Y_n)q(x)]=\mathbb E[H(Y_n)K_q(p)],
 \qquad K_q(p)=\int q(t)\,d\theta_p(t).
\]
Replacing $K_q$ by a continuous approximant costs at most $\|H\|_\infty$ times the $L^1$ error for the common past marginal, uniformly in $n$ and in the limit. Weak convergence now applies to both sides before removing the approximation. A countable dense family of $q$ and uniqueness of conditional laws give the asserted kernel. Neither final endpoint nor its shifted source may be added to $Y_n$ in this argument.

The graph of the centered-measure map need not be closed. The relevant fact is that each endpoint together with its measure has the same joint distribution at every stage. Projection of the weak limit therefore gives exactly this distribution. Also, the relative group element converges to the stated shear in the joint limit by continuity of the action and the error estimate in probability. Both endpoints are good almost surely, so the change-of-center identity applies there directly.

\section{Symmetry and counting}
\topic{From translated classes to a line of symmetries}
Fix a conditional realization where $w\ne0$ and the translation identity holds on a set of full $\theta_p$-measure. The image of this set under $x\mapsto -(x-x_0)^2$ is uncountable because each fiber contains at most two points. Differences of image values yield translations preserving the class of $M$ along $w$. These differences generate a dense subgroup since every proper closed subgroup of the real line is discrete. The class stabilizer is closed: if $v_j\to v$ and $(\tau_{v_j})_*M=c_jM$, evaluate against a nonnegative compactly supported continuous function having positive integral for both $M$ and $(\tau_v)_*M$. Such a test is a sum of two suitable bumps. Vague continuity of translation forces $c_j$ to converge to a finite positive scalar. Testing against all compactly supported continuous functions proves the assertion. This argument gives a nonzero symmetry with positive probability, which suffices for the ergodicity step in Section 6.

\topic{Exact boundary loss in Section 10}
Let $c_i=\HH(\omega_i\mid\omega_1^{i-1})$ under the selected word law. For $1\le l\le N$, the multiplicity $m_i$ of $c_i$ in the sliding-window sum is the number of integers $k$ with $0\le k\le N-l$ and $k<i\le k+l$. Hence $0\le m_i\le l$ and
\[
 \sum_{i=1}^N(l-m_i)=Nl-l(N-l+1)=l(l-1).
\]
Since $0\le c_i\le\log b$, the unnormalized loss is at most $l(l-1)\log b$, including when the two boundary regions overlap. In the limiting stationary law the unmarked conditional block entropy equals $lh_0$. Equality after adding the mark means zero conditional mutual information for every finite block. Cylinder sets generate the future sigma field, proving the claimed conditional independence.

\topic{Authorship and verification}
This preprint was primarily AI-generated. No portion was reported as checked and understood by a human. The finite checks do not verify the measure classification, conditional disintegrations or asymptotic conclusions. Theorems A--C remain subject to independent mathematical review.
\end{document}